\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Tr}{\operatorname{Tr}}
\title{Nonisomorphic Simple AF Algebras with the Same Corona}
\author{Haoxuan Ye}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We construct countably many pairwise nonisomorphic simple separable nonunital AF algebras whose corona algebras are all isomorphic, indeed to the very same corner in the corona of the stabilized CAR algebra. The construction changes a finite trace scale by adding a projection in the underlying ideal, leaving the multiplier projection unchanged modulo that ideal. This gives a negative answer to the isomorphic-corona question as formulated in Question~4.19 of \emph{Corona Rigidity}. The argument uses elementary projection comparison and normalized traces, rather than AF classification.
\end{abstract}


\section{Introduction}
For a nonunital $C^*$-algebra $A$, write $\M(A)$ for its multiplier algebra and $\Q(A)=\M(A)/A$ for its corona. A question attributed to Sakai and explicitly formulated in \cite[Question~4.19]{FGVV} asks whether two simple separable nonunital $C^*$-algebras with isomorphic coronas must themselves be isomorphic. It is also recalled in \cite{Farah2026}. The following construction addresses that precise formulation.

\begin{theorem}\label{thm:main}
There exist countably infinitely many pairwise nonisomorphic simple separable nonunital AF algebras having isomorphic simple corona algebras. All of them may be chosen as full hereditary subalgebras of the stabilized CAR algebra $M_{2^\infty}\otimes\K$.
\end{theorem}

The point is that the scale of a full hereditary subalgebra can be altered by a finite projection while the corresponding corona corner remains exactly the same. This argument is not a counterexample to the result for stable UHF algebras attributed to Elliott in \cite[Theorem~4.20]{FGVV}; see \cite{Elliott}. In fact, the examples below are all stably isomorphic.

\section{Construction and proof}
Let $D=M_{2^\infty}$ be the CAR algebra, let $J=D\otimes\K(\ell^2(\mathbb N))$, and write $\tau=\tau_D\otimes\Tr$ for its faithful semifinite trace, where $\tau_D(1)=1$ and $\Tr$ takes the value $1$ on rank-one projections. Let $(E_{ij})$ be the usual matrix units of $\K(\ell^2(\mathbb N))$, indexed by the positive integers.

For $n\geq 1$, choose a projection $d_n\in D$ of trace $2^{-n}$, using the matrix stage $M_{2^n}(\mathbb C)$ of $D$. The orthogonal series
\[
 p=\sum_{n=1}^\infty d_n\otimes E_{2n,2n}
\]
converges strictly to a projection of $\M(J)$. For each positive odd integer $\ell$ put
\[
 e_\ell=\sum_{j=1}^{\ell-1}1_D\otimes E_{2j-1,2j-1},
 \qquad p_\ell=p+e_\ell,\qquad A_\ell=p_\ell Jp_\ell ,
\]
with $e_1=0$. The two summands of $p_\ell$ are orthogonal.

The projection $p$ is not in $J$: compression by the finite matrix-coordinate approximate identity of $J$ leaves norm-one diagonal blocks arbitrarily far out. The same holds for $p_\ell$. Thus $p_\ell$ is the unit of $\M(A_\ell)$ but is not an element of $A_\ell$. The algebra $A_\ell$ is a nonzero hereditary subalgebra of the simple separable AF algebra $J$; it is therefore simple and full. To see its AF structure directly, put
\[
 f_{\ell,N}=e_\ell+\sum_{n=1}^N d_n\otimes E_{2n,2n}
 \quad(N\geq1).
\]
These projections form an increasing approximate identity of $A_\ell$, and
\[
 A_\ell=\overline{\bigcup_{N\geq1} f_{\ell,N}Jf_{\ell,N}}.
\]
Each of these corners is AF. Hence $A_\ell$ is AF and separable, and is nonunital since its multiplier unit does not belong to it.

\subsection{The identical corona corner}
Let $\pi:\M(J)\to\Q(J)$ be the quotient map. We use the standard multiplier-corner identification
\[
 \M(p_\ell Jp_\ell)=p_\ell\M(J)p_\ell.
\]
For completeness, regard $p_\ell J$ as a right Hilbert $J$-module with its usual inner product. Its compact endomorphisms identify with $p_\ell Jp_\ell$. Its adjointable endomorphisms identify with $p_\ell\M(J)p_\ell$, by extending an endomorphism by zero on $(1-p_\ell)J$. The multiplier algebra of the compact endomorphisms is the adjointable endomorphism algebra, proving the identification.

Restriction of $\pi$ to this multiplier corner is onto $\pi(p_\ell)\Q(J)\pi(p_\ell)$: lift any element of that corner to $\M(J)$ and compress by $p_\ell$. Its kernel is $p_\ell Jp_\ell$. Since $e_\ell\in J$, the image $\pi(p_\ell)$ is exactly $\pi(p)$ for every $\ell$. In particular,
\[
 \Q(A_\ell)\ \cong\
 \pi(p_\ell)\Q(J)\pi(p_\ell)
 =\pi(p)\Q(J)\pi(p).
 \tag{1}
\]
The common corner is nonzero since $p\notin J$.

\subsection{The trace distinguishes the ideals}
The approximate-unit projections satisfy
\[
 \tau(f_{\ell,N})=\ell-2^{-N}.
 \tag{2}
\]
In particular, $\tau$ restricts to a bounded trace of norm $\ell$ on $A_\ell$. Here boundedness follows first on the increasing union of the unital corners, where the trace norm equals the value on the unit, and then by continuity. Its norm is $\ell$ by (2).

Each nonzero unital corner $f_{\ell,N}Jf_{\ell,N}$ has a unique normalized trace. Indeed, for fixed $N$, all the finitely many $d_n$ involved may be taken in a common finite matrix stage of the CAR algebra. The corner is then the inductive limit of full matrix algebras, with their canonical unital embeddings, and their normalized traces determine the trace uniquely.

Any bounded positive trace on $A_\ell$ restricts on each such corner to a scalar multiple of $\tau$. Because the corners are nested and nonzero, these scalars agree. Their union is dense, so the unique trace of norm one on $A_\ell$ is
\[
 t_\ell=\frac{1}{\ell}\tau|_{A_\ell}.
\]
We claim that its set of projection values is precisely
\[
 \{t_\ell(q): q=q^*=q^2\in A_\ell\}
 =
 \frac{1}{\ell}\mathbb Z[1/2]\cap[0,1).
 \tag{3}
\]
Every projection of $J$ is Murray--von Neumann equivalent in $J$ to a projection from a finite-dimensional matrix stage, by approximation and norm-close projection equivalence. Its $\tau$-value is consequently dyadic. Every projection $q$ in $A_\ell$ is in turn Murray--von Neumann equivalent inside $A_\ell$ to a projection in some $f_{\ell,N}Jf_{\ell,N}$: the positive contraction $f_{\ell,N}qf_{\ell,N}$ converges in norm to $q$, and a spectral cut at $1/2$ gives the required nearby projection for large $N$. By (2) its trace is strictly less than $\ell$.

Conversely, let $r$ be any nonnegative dyadic number less than $\ell$. Choose $N$ with $r\leq\ell-2^{-N}$. The corner $f_{\ell,N}Jf_{\ell,N}$ contains projections of every dyadic $\tau$-value between zero and $\tau(f_{\ell,N})$: in a sufficiently large common matrix stage both $r$ and $\tau(f_{\ell,N})$ are integer multiples of the trace of a minimal projection. Taking a projection of the required rank proves the assertion. This proves (3).

An isomorphism $A_\ell\cong A_{\ell'}$ would carry the unique norm-one trace to the unique norm-one trace, and therefore preserve its set of projection values. Distinct positive odd integers give different sets in (3). Indeed, if $\ell,\ell'>1$, membership of $1/\ell$ in the set for $\ell'$ implies $\ell\mid\ell'$ because both integers are odd. Equality of the sets would give divisibility in both directions. If one integer is $1$ and the other is an odd integer greater than $1$, the reciprocal of the latter is not dyadic. Thus all the $A_\ell$ are pairwise nonisomorphic.

\subsection{Simplicity of the common corona}
We finally verify the additional assertion concerning simplicity. Let $a\in (A_\ell)_+$ be nonzero. Since an AF algebra has real rank zero, the hereditary subalgebra generated by $a$ contains a nonzero projection $r$, and $r\precsim a$ in Cuntz comparison. Choose $N_0$ with $2^{-N_0}<\tau(r)$. For all $M>N\geq N_0$,
\[
 \tau(f_{\ell,M}-f_{\ell,N})
 =2^{-N}-2^{-M}<\tau(r).
\]
Projection comparison in the stabilized CAR algebra implies that $f_{\ell,M}-f_{\ell,N}$ is Murray--von Neumann subequivalent to $r$: move both projections to a common sufficiently large finite matrix stage and compare ranks. This subequivalence also holds in $A_\ell$, since a witnessing partial isometry with its initial and final projections dominated by $p_\ell$ belongs to $p_\ell Jp_\ell$.

Consequently
\[
 f_{\ell,M}-f_{\ell,N}\precsim a
 \qquad(M>N\geq N_0).
\]
Together with the projection approximate identity, this is the continuous-scale condition. Each $A_\ell$ is nonelementary, since its nonzero unital CAR-type corners are infinite dimensional. Lin's theorem on simple corona algebras \cite{Lin} implies that $\Q(A_\ell)$ is simple. Equation (1) and the trace argument complete the proof of Theorem~\ref{thm:main}.

\section*{Scope and disclosure}
The counterexample concerns isomorphism of the original nonunital algebras, not stable isomorphism: full hereditary subalgebras of the separable stable algebra $J$ are stably isomorphic to $J$. No priority claim is made beyond identifying the counterexample to the precise modern formulation in \cite[Question~4.19]{FGVV}. 

This manuscript is submitted by Haoxuan Ye. The mathematical construction and proof were generated with AI assistance and independently cross-checked by other AI agents. The human submitter does not claim personal understanding or independent verification of the proof. Human expert scrutiny is invited. This manuscript is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}